\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.12in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,float,needspace}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={A dichotomy for Boolean promise constraints with weak 3-CNF relations},pdfauthor={Qian Peng and Peiwei Wu}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\Pol}{\operatorname{Pol}}
\newcommand{\PCSP}{\operatorname{PCSP}}
\newcommand{\OR}{\mathrm{OR}}
\newcommand{\NAE}{\mathrm{NAE}}
\newcommand{\F}{\mathbb F_2}
\newcommand{\Q}{\mathbb Q}
\newcommand{\D}{\{0,1\}}
\newcommand{\cT}{\mathcal T}
\newcommand{\xor}{\mathbin{\oplus}}
\newcommand{\refart}[2]{\href{#1}{#2}}
\newcommand{\name}[1]{\texttt{\detokenize{#1}}}
\title{A dichotomy for Boolean promise constraints\\ with weak 3-CNF relations}
\author{\href{https://orcid.org/0009-0009-2486-2485}{Qian Peng}\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}\qquad
\href{https://orcid.org/0009-0008-3096-1669}{Peiwei Wu}}
\date{9 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We classify finite Boolean promise constraint languages in which each weak relation is a
conjunction of clauses of width at most three on its own coordinates. The strong relations are
arbitrary. After checking for constant homomorphisms, seven operations tested in each admissible
output orientation distinguish polynomial-time solvability from NP-hardness. In the negative
branch, every polymorphism admits assignments forcing zero and one on a common set of at most five
coordinates. An eight-input example attains five both for a single output and for the common
support. For folded operations the optimal bound is two. On unordered instances, Datalog and
sublinear-width consistency solve exactly the templates admitting both ternary and quaternary weak
near-unanimity polymorphisms. The remaining positive cases either admit a definition in
fixed-point logic with counting (FPC) or lie in rank logic over the binary field outside FPC.
\end{abstract}

\section{Introduction}
A collection of individually tractable promise predicates can be hard. Consider the strong
predicates exact-one and the graph of NAND, each with weak predicate $\OR_3$. Allow both pins and
disequality. Ternary parity works on exact-one and majority works on the NAND graph. Each pair
admits a polynomial-time algorithm, but the combined language is NP-hard. The problem is to detect
an operation that works across all symbols, or to extract from incompatible local witnesses a
hardness property of every common operation.

We use an \emph{output certificate} for a Boolean operation $f$ to mean a partial assignment to
its inputs that forces a specified value of $f$ on every completion. The number of fixed
coordinates is its size. A bound for each of the two outputs can be used for hardness even when
$f$ does not commute with negation.

Let $\cT=(A,B)$ consist of two structures on $D=\D$ with the same finite relational signature and
a homomorphism $A\to B$. The decision problem $\PCSP(A,B)$ must accept $X\to A$ and reject
$X\not\to B$. It may answer either way on other finite structures. A polymorphism of arity $n>0$
is a homomorphism $A^n\to B$. We say that $\cT$ has \emph{weak width three} if every relation of
$B$ is definable by a 3-CNF using only its argument positions. Relation arity can exceed three.
Permitting existential auxiliary variables in this definition would allow projection of CNFs and
change the problem.

\begin{theorem}\label{thm:main}
For every fixed Boolean template of weak width three the following rule decides its complexity.
A constant homomorphism gives a polynomial-time algorithm. Otherwise, for each permutation
$h:A\to B$ that is a homomorphism, relabel the weak domain by $h^{-1}$. If any one of the seven
operations in Table~\ref{tab:tests} preserves every symbol in one such orientation, the combined
basic linear programming and affine integer programming relaxation (\textup{BLP+AIP}) solves the
promise problem in polynomial time.

If every test fails, the problem is NP-complete under promise-preserving polynomial-time
reductions. For every polymorphism at most five coordinates carry certificates for both outputs
and suffice as marks for injective choice. For some test-negative template, an eight-input
polymorphism requires five coordinates to force zero and four to force one, so five is optimal
both for the uniform per-output bound and for a common certificate support. For folded operations
the corresponding sharp certificate bound is two.
\end{theorem}

The marks can be chosen for all polymorphisms so that whenever a minor map is injective on the
marks of $f$, their image meets the marks of the resulting minor.

Here $f$ is \emph{folded} if $f(\bar x)=1-f(x)$, with $\bar x$ the bitwise complement. Disequality
enforces this identity. The theorem also covers completely unsigned templates, mixed asymmetric
relations and any choice of unary constraints. The polynomial algorithms and hardness implications
are unconditional. The assumption $\mathrm P\ne\mathrm{NP}$ is needed only to call the two
complexity labels mutually exclusive.

\begin{table}[htbp]\centering
\begin{tabular}{lll}\toprule
Test & Operation & Family or sandwich\\\midrule
$A_3$, $O_3$ & $x\land y\land z$, $x\lor y\lor z$ & Horn, dual Horn\\
$M_3$ & majority of $x,y,z$ & bijunctive\\
$P_3$ & $x\xor y\xor z$ & affine over $\F$\\
$L$, $H$ & $x\lor(y\land z)$, $x\land(y\lor z)$ & thresholds at $1/3$, $2/3$\\
$T_5$ & $[x_1+x_2+x_3>x_4+x_5]$ & alternating thresholds\\\bottomrule
\end{tabular}
\caption{The seven common-operation tests after orienting the weak domain.}\label{tab:tests}
\end{table}

\paragraph{Prior work and the obstruction at width three.}
Schaefer's Boolean CSP dichotomy gives the classical closure tests~\cite{schaefer}. For promise
templates, preservation is from strong rows to a weak output. One cannot in general iterate the
preserving operation. Brakensiek and Guruswami proved a dichotomy for symmetric Boolean promise
languages allowing variable negations~\cite{bg}. Ficak, Kozik, Ol\v{s}\'ak and Stankiewicz removed
the negation hypothesis for symmetric Boolean promise languages~\cite{fkos}.

Brandts and {\v Z}ivn{\'y}~\cite{bz} study extensions of $t$-in-$k$ on the strong side and
deletions from $\NAE$ on the weak side. Their Theorem~11 determines when BLP+AIP succeeds on the
former, and Theorem~14 gives a complexity dichotomy for the latter. At $k=3$ both families are
single-symbol cases of weak width three. Here Theorem~\ref{thm:main} recovers hardness for every
proper strong extension of exact-one or exact-two inside ternary $\NAE$. Up to permuting
positions, every such extension of exact-one contains the hard row set $\{001,010,011,100\}$ of
Daoud~\cite[Proposition~2.37 and Table~5.5]{daoud}. Enlarging the strong relation preserves
hardness, and complementing all bits gives the exact-two case. Both also follow from the companion
paper's outer-layer theorem~\cite{companion}. Our criterion applies to arbitrary mixtures of
symbols and gives sharp output certificates and a classification on unordered inputs.

Austrin, H{\aa}stad and Martinsson (AHM) study promise-usefulness for a single pair~\cite{ahm}.
Their folded pinned ternary OR-target table has 39 predicate classes, 33 easy and six hard. Their
Theorem~2.15 uses folding to turn one-output fixing assignments into hardness. For an idempotent
and unate minion, their Lemma~5.10 gives a certificate forcing one on at most $s+t-3$ inputs if
the zero-fixing closure omits $\mathrm{AND}_s$ and $\mathrm{ANDNOR}_t$ for some $s,t$. A common
family for a mixture cannot be read off from the individual labels, as the introductory example
shows.

Daoud proves the general two-sided fixing-assignment criterion in the unfolded
setting~\cite[\S2.5.2, Definitions 2.28--2.30 and Theorem 2.32, p.~17]{daoud}. A one-fixing
assignment in the dual minion is a zero-fixing assignment in the original minion after
complementing its prescribed inputs. Taking the identity minion homomorphism gives the criterion
used here. Daoud marks the union of the two supports in \S4.3.1, pp.~44--45. More generally his
theorem allows a minion homomorphism into any minion with bounded fixing assignments for itself
and its dual. His \S5.2, Table~5.1, p.~63, classifies twelve unfolded single-predicate ternary
promise-usefulness classes, nine useful and three useless. Our contribution is to prove that
\emph{every} test-negative mixed template of weak width three satisfies this criterion in all
arities, with explicit bounds. We give the short reduction to the published injective layered
condition of Banakh and Kozik~\cite[Theorem 3.1 and Appendix B]{bk}.

For a Boolean template all of whose polymorphisms are unate, Brakensiek, Guruswami, Kozik and Ren
(BGKR)~\cite[Theorem 2.6]{bgkr} give a dichotomy according to the existence of two-block
polymorphisms of sizes $(t,t+1)$ for every $t$. Our reduction proves unateness in the residual
cases and excludes $(3,4)$ blocks there (Table~\ref{tab:blocks}), so their theorem also gives the
decision split. Their Proposition~2.7 certifies input directions. Our direct hardness proof uses
published complexity theorems and gives certificates forcing both outputs, a sharp common support
of five for the marking argument, and the logical classification in Section~\ref{sec:logic}.

\paragraph{Plan of proof.}
Projection onto the coordinates of each weak clause preserves the entire polymorphism minion. On
the three-cube a successful common test extends to unbounded block symmetry. After the first six
tests fail, disjoint unions and tripartitions control every operation, up to simultaneous duality.
Failure of the seventh test then gives an explicit obstruction to large certificates. We prove the
hardness implication before counting the finite base languages. Section~\ref{sec:logic} compares
three levels of expressibility on unordered instances, namely Datalog, fixed-point logic with
counting (FPC) and rank logic over $\F$. For each positive template we identify the first level
that suffices. Corollary~\ref{cor:wnu} characterizes the Datalog cases by weak near-unanimity
operations of arities three and four.

\section{Orientations, clauses and common operations}\label{sec:positive}

For an input-position map $\pi:[n]\to[m]$, the minor $f_\pi$ is given by
$f_\pi(x)=f(x_{\pi(1)},\ldots,x_{\pi(n)})$. The collection $\Pol(A,B)$ of all positive-arity
polymorphisms is closed under minors and hence forms a minion~\cite{bbko}. Its unary operations
are those among the four Boolean maps that are homomorphisms. In particular the diagonal
$d_f(x)=f(x,\ldots,x)$ survives and $d_{f_\pi}=d_f$. If a constant $c$ survives, reject an
instance containing a symbol with empty strong relation and accept otherwise. A strong solution
never uses an empty strong relation, and the constant assignment is weakly satisfying on every
accepted instance. This includes the empty signature.

Without a constant, $d_f$ is a permutation $h$. Postcomposition with $h^{-1}$ identifies the
operations of diagonal $h$ with the idempotent polymorphisms of $(A,h^{-1}B)$. It commutes with
minors, and the weak structures are isomorphic. Test every symbol in this same orientation. Both
pins force the identity diagonal. A different change of labels, complementation on \emph{both}
domains, sends $f$ to its dual $f^d(x)=1-f(\bar x)$ and preserves idempotence. We will distinguish
both global changes from a coordinatewise change of literals at one clause.

\Needspace{10\baselineskip}
\begin{lemma}\label{lem:project}
Replace each symbol by the pairs $(\operatorname{pr}_J R^A,D^J\setminus\{b\})$, one for each weak
clause forbidding $b$ on distinct positions $J$. The polymorphism minion is unchanged in every
positive arity.
\end{lemma}
\begin{proof}
Delete tautologies and duplicate literals first. For a matrix of projected strong rows, lift each
row to a row of $R^A$. Evaluating its columns on $J$ gives precisely the projected output of the
lifted matrix. Conversely, a matrix of original rows projects to a legal input for each of its
clauses, whose conjunction defines $R^B$.
\end{proof}

\paragraph{Instance maps.} In the forward direction, split each occurrence into its projections. A strong assignment survives, and weak satisfiability is equivalent on the shared variables. For the reverse map, impose one original atom per projected occurrence with fresh variables outside $J$. Strong projected rows extend separately, and any weak extension satisfies the projected clause. A symbol with tautological weak side contributes no forward clauses. In a decision algorithm an empty strong occurrence permits immediate rejection under the promise. In a many-one map a weakly false nullary atom must survive as a false nullary atom or an equivalent empty/empty marker with a fresh variable. Erasing it can turn a NO instance into a YES instance. True nullaries require no constraint. For nonempty scopes shorter than three one may repeat positions in the matrix proof. For first-order maps on arbitrary padded instances, take the product of each side with a free Boolean coordinate for each new position. Add fresh arguments going forward and erase the dummy positions going back. A padded clause can itself be split into clauses forbidding the individual extensions of its forbidden tuple. These fixed replacements allow repeated instance variables and are finite-copy first-order constructions. The positive algorithm may consequently work on the projected instance. In an idempotent orientation every projected strong row avoids its forbidden tuple.

\subsection{The symmetric tests}
A \emph{sandwich} on the projected signature consists of relations between the strong and weak
ones. Deciding satisfiability in the intermediate structure solves the promise. For $A_3$ close
each projected strong relation under nonempty meets. On at most three positions any meet is
realized by at most three of its rows. Take a witness for each zero, or any row for an all-one
meet. Repetition then realizes the result with $A_3$. Thus this Horn closure lies in the weak
relation. The join argument is dual. Binary meet alone would fail to detect, for example, the meet
of $011,101,110$ against $\OR_3$.

For $M_3$ take all tuples supported on each unary and binary projection. These conditions are
bijunctive, and a supporting row for each pair of positions yields the desired ternary tuple by
majority. For $P_3$ take the affine hull over $\F$. An affine basis on three positions has at most
four points. Every affine combination is the sum of an odd subset of the basis, of size one or
three. These four sandwiches admit, respectively, meet and join of arbitrary arity, odd majority,
and odd parity as symmetric polymorphisms between the original structures, by
Lemma~\ref{lem:project}. Empty strong relations impose no test.

\begin{lemma}\label{lem:thirds}
Preservation by $L$ on the projected signature is equivalent to preservation by the strict $1/3$
threshold on every arity coprime to three. The dual statement holds for $H$ and the $2/3$
threshold.
\end{lemma}
\begin{proof}
For a threshold $\theta$, a tie-free matrix producing a forbidden tuple $b$ has a column-average
vector in the convex hull of its strong rows, strictly above $\theta$ in the one positions of $b$
and strictly below it elsewhere. Conversely any point satisfying these strict inequalities can be
approximated by frequencies of rows with common denominator arbitrarily large and coprime to
three.

We first reduce a violation at $\theta=1/3$ to at most three strong rows. In dimension three, move
in the direction $2b-(1,1,1)$ until reaching the boundary. The inequalities remain strict. Let $F$
be a proper face containing the endpoint. In lower dimension take $F$ to be the whole hull and
keep the original point.

Choose an inclusion-minimal set of vertices of $F$ whose convex hull contains the point. All
coefficients in the resulting convex combination are positive. An affine dependence would let us
vary the coefficients while keeping their sum and the point fixed until one coefficient vanished.
Thus the chosen vertices are affinely independent. Since $\dim F\le2$, at most three are needed. A
small perturbation of the coefficients within the simplex preserves the strict inequalities and
avoids the finitely many hyperplanes on which a subset of the coefficients sums to $1/3$.

With three coefficients, either one or two exceed $1/3$. Two large coefficients give binary OR.
With one large coefficient, the two smaller ones together either exceed $1/3$, giving $L$, or fall
below it, giving a projection. One or two vertices give only a projection or binary OR. Both are
minors of $L$, so a violation would contradict preservation by $L$. Conversely, repeating the
first input in the four-input threshold gives $L$ with weights $(2,1,1)/4$. Complementing the
tie-free comparisons gives the dual statement for $H$.
\end{proof}

\subsection{Alternating thresholds and positive planes}
Write $T_{2k+1}=[\sum_{i=1}^{k+1}x_i>\sum_{i=k+2}^{2k+1}x_i]$. Its coefficients are integers
summing to one, so $T$ commutes with complementation. For the analysis of one forbidden tuple $b$
we may therefore replace each strong row $r$ by $r\xor b$. Write $U$ for the resulting subset of
$D^3\setminus\{000\}$. Encode a tuple $abc$ by $4a+2b+c$ and a relation by the mask having bit $i$
set exactly when it contains tuple $i$.

\begin{lemma}\label{lem:planes}
For nonempty $U$, the operation $T_5$ preserves $U$ against $\OR_3$ if and only if every
$T_{2k+1}$ does so. These conditions are also equivalent to the existence of $w\in\{0,1\}^3$ and
$c>0$ with $w\cdot u=c$ for every $u\in U$. Preservation fails precisely when $U$ contains a
coordinate permutation of a row set in Table~\ref{tab:masks}.
\end{lemma}

\begin{table}[H]\centering
\begin{tabular}{rlll}\toprule
Mask & Strong rows & Add & Subtract\\\midrule
14 & 001, 010, 011 & 001, 010 & 011\\
134 & 001, 010, 111 & 001, 010 & 111\\
152 & 011, 100, 111 & 011, 100 & 111\\
106 & 001, 011, 101, 110 & 001, 001, 110 & 011, 101\\
232 & 011, 101, 110, 111 & 011, 101, 110 & 111, 111\\\bottomrule
\end{tabular}
\caption{Minimal obstructions to $T_5$ up to permutations of relation positions. The signed row sum in each line is coordinatewise nonpositive.}\label{tab:masks}
\end{table}

\begin{proof}
In the first three rows of the table add a cancelling pair to obtain five summands. Conversely
enumerate the $2^7$ subsets of the nonzero cube. For each nonempty subset, test containment in one
of the eight masks below.
\[
  \begin{array}{cl}
22,104 & \text{sum of all coordinates equals one or two},\\
60,90,102 & \text{sum on a pair equals one},\\
170,204,240 & \text{one specified coordinate equals one}.
\end{array}
\]
These are exactly the maximal positive binary-weight planes on the cube. Sixty nonempty subsets
pass. Of the 67 remaining nonempty subsets, delete each row in turn to find the 13
inclusion-minimal failures. Sorting their masks under the six coordinate permutations gives the
five listed masks. This specifies the finite check using only containment of eight-bit masks. For
any supported subset and any alternating row sum $s$, one has $w\cdot s=c>0$. Some coordinate of
$s$ is positive, giving preservation in every odd arity.
\end{proof}

\begin{remark}[Sign convention in AHM]
With AHM's one-based indexing and $s=\sum_{i\ {\rm odd}}x_i-\sum_{i\ {\rm even}}x_i$, the formula
printed in Definition~2.20 of the full version~\cite{ahm} is
\[
 \Bigl[\sum_i(-1)^{1+i+x_i}>0\Bigr]=[1-2s>0]=[s\le0].
\]
This complements the idempotent $[s>0]$ used in the tractability discussion and examples. For
Lemma~4.5, under the printed formula the singleton $\{111\}$, which lies on a positive plane, maps
on repeated copies to $000$. Under the idempotent convention take $\{001,010,011\}$. The normal
$(1,0,0)$ gives common value zero, while $001+010-011=000$ witnesses failure.
Daoud~\cite[Lemma~2.42, pp.~21--22, footnote~1]{daoud} identified this zero-level defect and
records consulting AHM. His corrected criterion in arbitrary arity characterizes preservation
against OR by the full alternating-threshold family via a nonnegative integer normal with positive
common value. At width three, Lemma~\ref{lem:planes} shows that $T_5$ alone tests the family, a
binary normal suffices, and failure has five minimal obstruction types up to permutation.
\end{remark}

For the seven positive tests we now have symmetric operations in unbounded arities or alternating
operations with two symmetric blocks of unbounded minimum size. Postcompose by $h$ to return them
to the original template. The BLP+AIP characterization is Theorem~5.1 of the 2020
\emph{SIAM Journal on Computing} paper~\cite{bgwz}. In arXiv:1907.04383v3 the sufficient
algorithmic direction is Theorem~3 and the equivalence is Theorem~4. For any $k\ge1$, an
alternating operation already has blocks $(k,k+1)$. For a symmetric family, use the operation on
one block and ignore the other. One of $k,k+1$ is odd, and at least one is coprime to three.

\Needspace{12\baselineskip}
\section{From failed tests to five unsigned obstructions}\label{sec:residual}

Fix an admissible diagonal and work in its idempotent orientation. Identify an input with its
support in $N=[n]$, and call $S$ winning or losing according as $f(S)$ is one or zero. To pass
from finite test failures to operations of arbitrary arity, we will show that a single choice of
duality puts the whole orientation in $K$. Define $K$ to be the minion of \emph{idempotent}
operations satisfying the following two laws on supports.
\begin{align}
 &X,Y\text{ disjoint and losing}\ \Longrightarrow\ X\cup Y\text{ loses},\label{eq:loss}\\
 &\text{in every tripartition of }N\text{ at least one part loses}.\label{eq:partition}
\end{align}
Throughout, partitions may have empty parts. The two laws are preservation of the atoms $(41,1)$
and $(22,7)$, where $(r,b)$ denotes rows of mask $r$ against the clause forbidding the integer
$b$. In the first atom the three possible rows $000,011,101$ give columns $X,Y,X\cup Y$ for
disjoint $X,Y$. In the second, $001,010,100$ give an arbitrary tripartition.

\begin{lemma}\label{lem:cover}
If $A_3,O_3,M_3,P_3,L,H$ all fail, then either all the idempotent polymorphisms belong to $K$, or
their duals all belong to $K$.
\end{lemma}
\begin{proof}
For each of the first four failures choose a witnessing clause and an inclusion-minimal set of
rows. At most three rows are needed because the operations are ternary. Sort the pair $(r,b)$
lexicographically over the six permutations of relation positions. The resulting lists are given
below. To generate a list, take each set of at most three rows and evaluate the operation on every
triple with repetition. Retain the outputs absent from the input set and from the outputs of all
proper subsets. This also verifies minimality. We seek one choice of $K$ or its dual for the
entire orientation. Each defining atom has only three strong rows, so grouping equal rows
compresses any higher-arity violation to a ternary minor (unused inputs may be added). Relation
masks address $abc$ by $4a+2b+c$, most significant bit first. For example, $14=(00001110)_2$
selects $001,010,011$. Operation tables use the opposite order, with address $x_1+2x_2+4x_3$.

\begin{center}\small
\begin{tabular}{cl}\toprule
Test & Minimal witnesses $(r,b)$\\\midrule
$A_3$ & $(6,0),(24,0),(40,1),(104,0)$\\
$O_3$ & $(6,3),(22,7),(24,7),(40,7)$\\
$M_3$ & $(22,0),(41,1),(104,7),(134,3)$\\
$P_3$ & $(7,3),(11,2),(14,0),(22,7),(25,7),(26,6),(41,6),(42,7),$\\
      & $(44,4),(104,0),(131,6),(134,4),(137,4),(138,5),(152,0),(168,1)$\\\bottomrule
\end{tabular}
\end{center}

For each of the $4\cdot4\cdot4\cdot16$ choices, intersect the allowed ternary tables of the four
atoms. Remove the input permutations of $L,H$, all absent in the template. The resulting set $V$
always satisfies
\[
                 V\subseteq K^{(3)}
           \qquad\text{or}\qquad
                 \{g^d:g\in V\}\subseteq K^{(3)}.
\]
For reproducibility, encode $g$ by its output bit at address $x_1+2x_2+4x_3$. Test each of the 64
endpoint-fixed tables against every ordered triple of strong rows in an atom. Remove the six
hexadecimal tables
$\mathtt{EA,EC,F8,A8,C8,E0}$. The two defining atoms of $K$ in the same encoding give
\[
 K^{(3)}=\{\mathtt{8E,AA,AE,B2,BA,CC,CE,D4,DC,EE,F0,F2,F4,FA,FC}\}.
\]
Containment and dual containment now use only two intersections of bit sets. The supplement
evaluates these inclusions in the kernel.

Duality commutes with minors, so the row-grouping argument applies on the chosen side. The
inclusion therefore holds for the entire orientation, including all refinements of the four
witness atoms.
\end{proof}

The first six failures thus put the entire orientation in $K$ up to simultaneous duality, and if
the seventh test fails, it supplies a clause violated by $T_5$ in that same orientation.
Complementary sets cannot both lose by~\eqref{eq:loss}, since $N$ wins. Equivalently $f^d\le f$
pointwise. Disjoint winning sets have losing complementary remainder by~\eqref{eq:partition}, so
their union wins. Set
\[
                 I=\{i:f(\{i\})=1\},\qquad J=N\setminus I .
\]
Adding a singleton of $I$ preserves a win and adding one of $J$ preserves a loss. Thus $f$ is
increasing on $I$ and decreasing on $J$ (unate). Every nonempty subset of $I$ wins. Also
$I\ne\varnothing$, since disjoint unions of losing singletons cannot give $N$. For $Q\subseteq I$
with $|Q|\ge2$, splitting $Q$ into two winning parts forces $Q^c$ to lose. Specifying zero on all
of $I$ forces zero, since every subset of $J$ loses. Specifying one on $I$ forces one, since even
$N$ wins.

\paragraph{The sign of a clause.}
Choose a clause where $T_5$ fails. Write $U=R\xor b$ for its normalized strong rows, and $u_j$ for
column $j$ of a matrix of rows in $U$. The exact signed test is
\begin{equation}\label{eq:signed}
 \bigvee_{j:b_j=0} f(u_j)\ \lor\!
 \bigvee_{j:b_j=1} f^d(u_j)=1 .
\end{equation}
For example $b=101$ gives $f^d(u_1)\lor f(u_2)\lor f^d(u_3)$. Each complemented column is
complemented again at its output literal. This local XOR is separate from weak-domain relabeling
by $h^{-1}$ and simultaneous duality. Because $f^d\le f$ in $K$, replacing each dual occurrence by
$f$ keeps the disjunction true. Alternating threshold itself is folded, even after simultaneous
duality. Lemma~\ref{lem:planes} now gives one of the five masks, contained in $U$ up to coordinate
permutation, that \emph{every} such $f$ preserves against positive OR.

\paragraph{The two-block comparison.}
A table for blocks of sizes $(k,k+1)$ depends only on their two Hamming weights $a,b$. Index its
cells by $a+(k+1)b$. Idempotence fixes the first and last of the $(k+1)(k+2)$ cells. For an atom,
enumerate two multisets of strong rows of the respective block sizes. Each of the three pairs of
column sums specifies a table cell. Exclude exactly the assignments giving the forbidden triple on
those cells. Intersect these restrictions for the two defining atoms of $K$, then add one mask at
a time.
\begin{table}[H]\centering
\begin{tabular}{crrrrrr}\toprule
Blocks & $K$ & $+14$ & $+134$ & $+152$ & $+106$ & $+232$\\\midrule
$(1,2)$ & 3 & 2 & 2 & 2 & 3 & 3\\
$(2,3)$ & 4 & 1 & 1 & 1 & 2 & 3\\
$(3,4)$ & 3 & 0 & 0 & 0 & 0 & 0\\\bottomrule
\end{tabular}
\caption{Idempotent block tables before and after imposing each unsigned obstruction.}\label{tab:blocks}
\end{table}

\begin{corollary}\label{cor:block}
A fixed Boolean template of weak width three lies in the positive branch of Theorem~\ref{thm:main}
if and only if it has a seven-input polymorphism symmetric within blocks of sizes $(3,4)$.
\end{corollary}
\begin{proof}
A constant operation has the required symmetry, and every common positive test supplies these
blocks by Section~\ref{sec:positive}. In a negative orientation, the only three endpoint-fixed
$(3,4)$ tables surviving in $K$ are $\mathtt{88CEE},\mathtt{8CCEE},\mathtt{F7310}$. Each fails
every one of the five obstructions in Table~\ref{tab:blocks}. Both simultaneous duality and
weak-domain relabeling preserve block symmetry, so this excludes such a polymorphism on either
diagonal.
\end{proof}
The smaller block sizes $(2,3)$ do not characterize the positive branch. The pinned template
$K+(232,0)$ of Section~\ref{sec:sharp-five} is hard and still has three idempotent $(2,3)$ tables,
as the $+232$ column shows.

\section{Output certificates and the hardness implication}\label{sec:certs}

\begin{lemma}\label{lem:cert}
An operation in $K$ preserving any one of the five masks of Table~\ref{tab:masks} against $\OR_3$
has a set of at most five coordinates carrying both a zero certificate and a one certificate.
\end{lemma}
\begin{proof}
For masks 14, 134 and 152 suppose there were disjoint positive pairs $U,V\subseteq I$. Put $X=U^c$
and $Y=V^c$. Each loses, $X\cup Y=N$, and $X\cap Y$ loses as the complement of $U\cup V$. For mask
14 the columns $\varnothing,X,Y$ give only allowed rows. For 134 use $X\cap Y,X,Y$. For 152 use
$X,Y,Y$. All outputs would be zero. Thus $|I|\le3$. For 232 the complements of three disjoint
positive pairs would all lose, although every coordinate belongs to at least two of these
complements. This yields a forbidden matrix of weight-two and weight-three rows, so $|I|\le5$.
Fixing all of $I$ as above gives both certificates.

Mask 106 is the graph of NAND. Its preservation says that for every $X,Y\subseteq N$,
\begin{equation}\label{eq:nand}
         f(X)\lor f(Y)\lor f\bigl(N\setminus(X\cap Y)\bigr)=1 .
\end{equation}
If $|I|\le5$, then $I$ carries both certificates. Suppose $|I|\ge6$. We look for a positive pair
whose effect as the negative inputs vary is controlled by a single coordinate of $J$.

For $Q\subseteq I$, $|Q|\ge2$, put $a_Q(S)=f(Q\cup S)$ for $S\subseteq J$. This is decreasing,
with $a_Q(\varnothing)=1$. Apply~\eqref{eq:nand} to $Q\cup S$ and $Q\cup(J\setminus S)$. Their
intersection is $Q$ and its complement loses. Hence
\begin{equation}\label{eq:side}
                   a_Q(S)\lor a_Q(J\setminus S)=1 .
\end{equation}
If $Q,Q'$ are disjoint, each has size at least two, and $I\setminus(Q\cup Q')$ is nonempty, the
sets $Q\cup S$, $Q'\cup(J\setminus S)$ and the positive remainder partition $N$. The third set
wins, so the first two cannot both win. Exchange $S$ and $J\setminus S$ for the reverse
prohibition. By~\eqref{eq:side} each slice wins on at least one side, and these prohibitions force
the same unique winning side in both slices. In particular their common slice is self-dual on $J$.

Partition $I=A\sqcup B\sqcup C$ with $|A|=|B|=2$, putting all remaining coordinates in $C$. Each
part has size at least two, and each pair leaves the third part nonempty. The comparisons above
identify $a_A,a_B,a_C$ with one decreasing function $g$ satisfying $g(S)=1-g(J\setminus S)$.

\Needspace{6\baselineskip}
Suppose disjoint $S,T\subseteq J$ win for $g$ but $S\cup T$ loses. Then $J\setminus(S\cup T)$ wins
by self-duality. The three sets
\[
        A\cup S,\qquad B\cup T,\qquad C\cup\bigl(J\setminus(S\cup T)\bigr)
\]
partition $N$ into winners, contradicting~\eqref{eq:partition}. Thus the winning sets of $g$ are
closed under disjoint union. As $g(\varnothing)=1$ and $g(J)=0$, disjoint-union closure implies
that some singleton $\{j\}$ loses. Its complement wins. Monotonicity on either side gives
\[
                     g(S)=1\quad\Longleftrightarrow\quad j\notin S .
\]
The losing singleton is unique, as evaluating at any singleton distinguishes the proposed
controlling coordinates.

Fixing $A$ to one and $j$ to zero forces one. The least favorable completion has support
$A\cup(J\setminus\{j\})$, which wins. Take $p\in I\setminus A$. For any $Y$ containing
$A\cup\{p\}$ and missing $j$, the sets $Y\setminus\{p\}$ and $\{p\}$ win. Their complementary
remainder loses. Thus fixing $A\cup\{p\}$ to zero and $j$ to one forces zero. The zero certificate
uses $A\cup\{p,j\}$ and the one certificate uses its subset $A\cup\{j\}$.
\end{proof}

\begin{proof}[Proof of the hardness assertion in Theorem~\ref{thm:main}]
Return first from simultaneous duality, then from diagonal normalization. Both changes preserve
certificate supports. An output relabeling permutes the outputs, and duality also complements the
prescribed input bits. For each original polymorphism $f$, choose opposite certificates on
$S_0(f),S_1(f)$ as in Lemma~\ref{lem:cert}. Mark their union $C(f)$, which lies in the common
support of size at most five.

Let $\pi:[n]\to[m]$ be any minor map \emph{injective on $C(f)$}. The zero certificate pushes to a
consistent zero certificate for $f_\pi$ on $\pi(S_0(f))$, since each completion pulls back to a
completion for $f$. Its support meets $S_1(f_\pi)$, by incompatibility of the outputs. In
particular $\pi(C(f))\cap C(f_\pi)\ne\varnothing$. Global injectivity or surjectivity is
unnecessary. This adjacent-pair property implies the injective layered condition, since the
required injectivity in a layer includes that layer's chosen marks. Banakh--Kozik's Theorem~3.1
and Appendix~B~\cite{bk} therefore give NP-hardness for decision PCSP. The argument applies to the
entire minion at once, as required by the theorem. A strong assignment certifies a YES input in
NP.
\end{proof}

\subsection{Why five coordinates are necessary}\label{sec:sharp-five}
Take both pins and the three atoms $(41,1),(22,7),(232,0)$. The pins force the identity diagonal.
On $(41,1)$, meet fails on $011,011,101$, majority and $L$ on $000,011,101$, and $H$ on
$011,000,101$. Each output is $001$. The three unit rows of $(22,7)$ give $111$ under join and
parity. In $(232,0)$, adding $011,101,110$ and subtracting $111,111$ gives zero in each
coordinate, so $T_5$ fails. This places the template in the negative branch.

Give five inputs weight $+1$ and three weight $-1$. For a support $X$ let $\sigma(X)$ be its total
weight and put $f(X)=[\sigma(X)>0]$. The empty and full supports have weights zero and two, so $f$
preserves both pins. Disjoint nonpositive sets have nonpositive union, and three positive integer
weights cannot sum to two. These are the two laws of $K$. For $(232,0)$ each strong row has at
least two ones, so the complements of the three column supports are pairwise disjoint. If a column
loses, its complement has weight at least two and hence contains at least two positive inputs.
Three losing columns would require six distinct positive inputs. Thus $f$ preserves all three
atoms.

The maximum attainable weight is five. Fixing any four inputs decreases the maximum by at most
four, leaving a winning completion. Fixing all five positive inputs to zero forces zero. Likewise
the minimum weight is $-3$, and fixing three inputs raises it by at most three. Setting four
positive inputs to one forces one. The minimum certificate sizes are therefore five for zero and
four for one. The five positive inputs carry both certificates, and the zero certificate alone
rules out a smaller common support. This proves optimality for uniform output certificates and for
marks carrying opposite certificates. The minimum number of marks for an arbitrary injective
choice remains a separate question.

\subsection{The sharp folded bound}
In a folded template the only possible positive tests are $M_3,P_3,T_5$. More locally, suppose a
single idempotent folded polymorphism $f$ is under consideration in an orientation missing these
three tests. Its minors are folded. A failed majority gives the three singleton rows after
normalizing the forbidden tuple, since each of three nonzero rows has a one and each column has at
most one. Thus every tripartition has a winning part. By folding this implies disjoint losing
union closure and some singleton wins. We may enforce disequality on the orientation while
retaining $f$.

If the ternary alternating operation $T_3$ is absent, its permutations are absent too. Of the
eight folded idempotent ternary tables there remain only the three projections, since the other
five are majority, parity and the three permutations of $T_3$. Hence in any tripartition exactly
one part wins. For disjoint $X,Y$, taking the third part to be $(X\cup Y)^c$ and using folding
gives $f(X\cup Y)=f(X)+f(Y)$ over the integers. Exactly one singleton wins and $f$ projects onto
it.

If $T_3$ is present, the first three lines of Table~\ref{tab:masks} are impossible. For mask 232,
three disjoint winners would give three losing complements whose columns contain only rows of
weight at least two. There are at most two winning singletons. Setting them to zero forces zero by
disjoint losing union closure. For mask 106, folding in~\eqref{eq:nand} gives closure of losing
sets under intersection, hence closure of winning sets under union. Take a winning singleton $i$.
Its complement $E$ loses. If $E$ contains no winning subset, $i=0$ forces zero. Otherwise the
union of all winning subsets of $E$ wins and is a proper subset of $E$. A coordinate $j$ in the
difference makes $i=0,j=1$ a zero certificate. A folded operation has the opposite certificate on
the same support by complementing its assignment. Thus two marks suffice for injective choice in a
folded minion.

To attain the bound, take the two pairs from the introduction, with pins and disequality. Majority
fails on the three singleton rows of exact-one. On the NAND graph $011\xor101\xor110=000$, and
mask 106 excludes $T_5$. Let $f$ have a control input and at least two data inputs. At control
zero output the OR of the data, and at control one output their AND. This operation is idempotent
and folded. Its losers are closed under disjoint union because any loser without the control is
empty. This gives preservation of exact-one against OR, since three disjoint losers cannot cover
$N$. Its winners are closed under union because a winner with the control contains all data
inputs. By folding this gives losing intersection closure and hence~\eqref{eq:nand}. Any single
fixed coordinate leaves both outputs possible, whereas the control and one data input can force
either output. This proves sharpness for the folded bound.

\section{Base languages, refinements and two orientations}\label{sec:census}

The four witnesses in Lemma~\ref{lem:cover} define a \emph{base language} consisting of these four
clause pairs and both pins to impose idempotence. Every instance of the four failures refines at
least one base language, in the sense that its idempotent minion is contained in that of the base.
Indeed, each base atom has at most three strong rows, so any distinguishing operation has a
distinguishing ternary minor. Thus equality of the ternary spectra decides equality of the entire
base minions. An additional clause with four strong rows can impose a further restriction. The
general certificate proof is needed to handle these refinements.

Table~\ref{tab:classes} groups 1,024 four-witness choices into 14 distinct pinned base minions.
The single-symbol census below counts a different set of objects, the 50,267 labeled ternary
strong/weak pairs admitting a homomorphism.

\begin{table}[H]\centering
\begin{tabular}{crrrcl}\toprule
Class & Choices & Dual & Ternary tables & Non-unate member & Further tests\\\midrule
0 &624&0&3&no&none\\
1 &192&1&6&no&$T_5$\\
2 &20&9&9&no&$L$\\
3 &16&8&15&yes&$L$\\
4 &16&10&18&yes&$L,T_5$\\
5 &20&12&6&no&none\\
6 &16&11&12&no&none\\
7 &16&13&15&no&$T_5$\\
8 &16&3&15&yes&$H$\\
9 &20&2&9&no&$H$\\
10&16&4&18&yes&$H,T_5$\\
11&16&6&12&no&none\\
12&20&5&6&no&none\\
13&16&7&15&no&$T_5$\\\bottomrule
\end{tabular}
\caption{Pinned base minions, numbered by first occurrence in lexicographic product order in Lemma~\ref{lem:cover}. Further tests are common to all four atoms.}\label{tab:classes}
\end{table}

Table~\ref{tab:classes} counts 328 positive choices and 696 hard choices \emph{among the base languages}.

\Needspace{5\baselineskip}
Class 2 shows why omitting the four classical operations and $T_5$ does not suffice for hardness.
Its $1/3$ threshold of arity $3m+1$ requires at least $m+1$ fixed coordinates to force one and at
least $2m+1$ to force zero. Both bounds are attained.

To check the non-unate column, retain an input whose direction reverses and group the other inputs
by their two bits in the two contexts of reversal. This compresses any failure of unateness to at
most five inputs. Enumerating the two contexts and solving the finite truth-table constraints
gives the indicated four classes. Each of these already has a successful thirds test.

Dropping the pins on the same four atoms gives 792 positive choices and 232 hard choices. Of the
696 pinned hard choices, 400 then admit Datalog, 64 admit FPC outside Datalog, and 232 remain
hard. Of the 328 pinned positive choices, all initially in FPC outside Datalog, 112 then admit
Datalog. Section~\ref{sec:logic} proves the logical distinctions.

\paragraph{One switch of diagonal changes the answer.}
Take $(6,0),(22,7),(22,0),(7,3)$. In the identity orientation the four atoms witness respectively
the failures of meet, join, majority and parity. Checking the remaining three operations gives no
success. With pins this is hard. Without pins, constants fail because some weak atoms exclude
$000$ and others exclude $111$. Every atom also admits the complement diagonal. Its four forbidden
tuples have integers $7,0,7,4$ after relabeling. Against these four and the same strong rows,
exactly $L$ and $T_5$ pass. Thus this single global change gives a polynomial-time algorithm. For
a hard example with both diagonals take crisp ternary $\NAE=D^3\setminus\{000,111\}$. Projections
and their output complements realize both diagonals in every arity. In the identity orientation
the only idempotent ternary polymorphisms are projections, as can be checked on the six strong
rows. Moreover $T_5$ fails already on the singleton rows $001,010$ and the row $011$, with a
cancelling pair. The complemented weak relation is $\NAE$ again, so neither orientation passes.

\paragraph{A single ternary symbol.}
All $256^2$ labeled strong/weak mask pairs may be tested by coordinatewise evaluation. The
identity inclusions number $3^8=6{,}561$. With no pins they give 51 hard and 6,510 positive pairs.
With both pins they give 192 hard and 6,369 positive pairs. Allowing any homomorphism and no pins
gives 50,267 valid pairs in total, 89 hard and 50,178 positive. These are counts of labeled
templates. Quotienting by coordinate or domain symmetries would change them.

\Needspace{14\baselineskip}
\section{Descriptive complexity on unordered instances}\label{sec:logic}

A Datalog refutation program uses positive rules and derives $\bot$ on every NO instance and on no
YES instance. FPC denotes fixed-point logic with counting, and $\mathrm{FPR}(\{2\})$ adds rank
over $\F$. A decision sentence separates the two sides of the promise. Write $n$ for the size of
the input universe.

\begin{theorem}\label{thm:logic}
On the positive branch of Theorem~\ref{thm:main}, apply the following rows in order. Each required
set of operations must work in one admissible orientation.
\begin{center}\normalfont
\begin{tabular}{ll}\toprule
Condition & Least of the three levels\\\midrule
Constant, or one of $A_3,O_3,M_3$, or both $P_3,T_5$ & Datalog\\
One of $L,H,T_5$ & FPC, outside $o(n)$-width\\
$P_3$ & $\mathrm{FPR}(\{2\})$, outside FPC\\\bottomrule
\end{tabular}
\end{center}
\end{theorem}

\paragraph{The Datalog upper bounds.}
The rules can read the original instance directly. General first-order interpretations need not
preserve Datalog under pullback. For each fixed symbol $R$ and clause scope $J$, introduce the
rule
\[
             P_{R,J}(\bar x_J)\ \leftarrow\ R(\bar x).
\]
Keep the actual arity of a short clause. Distinct clauses on one scope may use separate predicate
names. A symbol with empty strong side gives $\bot\leftarrow R(\bar x)$, also for nullaries. For a
constant this test suffices. For meet and join, guard the usual Horn or dual-Horn propagation
rules of the fixed sandwich by the projected fact. For majority use the unary and binary
exclusions of the bijunctive sandwich, with implication reachability as below.

Suppose $P_3$ and $T_5$ both survive. Enforce unary arc consistency on the strong local tables,
respecting repeated variables within each occurrence. Reject upon an empty table or domain. From
the remaining tables keep all unary and binary projections, and test the resulting 2-SAT instance.
Any strong solution survives both steps. For the converse direction take any solution $z$ of the
binary instance. Keep its singleton-domain variables fixed and flip every other variable once,
globally.

Suppose the resulting assignment violates a clause, and normalize each literal to zero at the
forbidden tuple. Fixed positions have normalized value zero in every remaining strong row. All
free positions of the unflipped $z$ have normalized value one. Every pair of these ones has local
support. With at most two free positions they are therefore jointly supported (use unary support
for a singleton). With three, if $111$ is missing, pair support requires $110,101,011$, whose
parity gives the forbidden $000$. Hence a remaining row realizes one at all free positions. By
Lemma~\ref{lem:planes} its positive supporting equation has value $c$ equal to the sum of all
weights on free positions. Equality on \emph{every} remaining row forces each positively weighted
free position to be one throughout. There is at least one such position since $c>0$, contradicting
its two surviving values. With no free position every local row would instead have weight zero.
Thus the global flip is weakly satisfying.

For example, with both pins and disequality in the template, use one exact-one-to-$\OR_3$ atom on
three free variables. It admits parity and $T_5$. The solution $000$ of its binary projections
violates the weak clause, but the flip gives $111$, which satisfies it. Pins used on separate
variables stay fixed.

Here are the positive rules implementing the two steps. Fix a projected symbol $P$ with strong
table $U$. For $t\in U$ let $E^P_t(\bar x)$ mean that this tuple is excluded at $P(\bar x)$, and
let $F_a(x)$ mean that $x=a$ is forbidden. Only the exclusion predicates $E^P_t$ depend on $P$.
The forbidden values $F_a$ and forbidden pairs $B_{ab}$ are shared across symbols. For each
position $i$, and each pair $i,j$ with $t_i\ne t_j$, respectively, use
\[
\begin{aligned}
 E^P_t(\bar x)&\leftarrow P(\bar x), F_{t_i}(x_i),\\
 E^P_t(\bar x)&\leftarrow P(\bar x), x_i=x_j .
\end{aligned}
\]
The equality in the second rule is implemented by repeating the variable in those positions. For
each position and each pair of distinct positions add the rules
\[
\begin{aligned}
 F_a(x_i)&\leftarrow P(\bar x),\ \bigwedge_{t\in U:\ t_i=a} E^P_t(\bar x),\\
 B_{ab}(x_i,x_j)&\leftarrow P(\bar x),\ \bigwedge_{t\in U:\ (t_i,t_j)=(a,b)} E^P_t(\bar x).
\end{aligned}
\]
An empty conjunction leaves just the guard. Exhausting all $t\in U$ gives $\bot$.

\Needspace{6\baselineskip}
Write $I_{ab}(x,y)$ for the implication $x=a\Rightarrow y=b$ and $\bar a=1-a$. Close implications
by the rules
\[
\begin{aligned}
 I_{a\bar b}(x,y)&\leftarrow B_{ab}(x,y),&
 I_{b\bar a}(y,x)&\leftarrow B_{ab}(x,y),\\
 I_{a\bar a}(x,x)&\leftarrow F_a(x),&
 I_{ac}(x,z)&\leftarrow I_{ab}(x,y), I_{bc}(y,z),\\
 F_a(x)&\leftarrow I_{a\bar a}(x,x),&
 \bot&\leftarrow F_0(x), F_1(x).
\end{aligned}
\]
The Boolean subscripts index finitely many predicates and rules. Every exclusion is sound on
strong solutions. At saturation without contradiction, the implication graph admits a satisfying
assignment by the 2-SAT criterion, and the local supports used in the flip argument survive.

\paragraph{Thresholds at one and two thirds.}
For $\theta=1/3$ or $2/3$, form the local-marginal polytope of the strong instance. Assign a
distribution to the strong rows of each occurrence, with a common marginal $p_v$ for each variable
$v$. Reject if the polytope is empty or some $p_v$ is identically $\theta$. A strong Boolean
solution passes.

If the test passes, no tie hyperplane contains the affine hull. Their finite union cannot cover
the relative interior, where rational points are dense. Thus one rational point avoids all ties,
and rounding at $\theta$ gives a weak solution by Lemma~\ref{lem:thirds}. The test needs only
feasibility and the extrema of each $p_v$, all definable in FPC by rational linear programming on
unordered indices~\cite{adh}.

\paragraph{Alternating threshold.}
By Lemma~\ref{lem:planes}, fix a supporting equation $w\cdot d=c>0$ for each symbol and clause, to
be used at every occurrence. Undo the literal changes by substituting $x_v$ or $1-x_v$. Let $V$ be
the joint rational affine solution space of \emph{all} these equations. Accept if $V$ is nonempty
and every coordinate constant on $V$ is Boolean. A strong solution passes. Write $V=x^0+U$. For
each varying coordinate, the directions in $U$ vanishing there form a proper hyperplane. A finite
union of such hyperplanes cannot cover a rational vector space. Choose a direction outside their
union. For sufficiently large $t$, each coordinate of $x^0+tu$ is at most zero or at least one.
Round the former to zero and the latter to one. At a forbidden output all its normalized literal
values before rounding would be nonpositive. This contradicts $w\ge0$ and $c>0$. If all
coordinates are fixed, use $u=0$. Empty strong occurrences have already been handled.

For example, one clause forbids $000$ on exact-one strong rows and gives $x+y+z=1$. Another
forbids $111$ on rows with $x\ne y$ and gives $(1-x)+(1-y)=1$. Their shared equations force $z=0$,
while $x+y=1$ still permits $(-1,2,0)$. Rounding gives $010$, which satisfies both clauses. On a
repeated triple $(v,v,v)$, exact-one against $\NAE$ gives $3v=1$. The only point fails the
fixed-coordinate test. In general each varying coordinate ranges over all of $\Q$, so the
fixed-coordinate test is equivalent to feasibility of $V\cap\{x_v=0\}$ or $V\cap\{x_v=1\}$ for
every $v$. This is an FPC test by~\cite{adh}.

\paragraph{Consistency width and Datalog.}
We use the definition of width in Atserias and Dalmau~\cite[\S3.1 in the full version]{ad}. For
$k\ge1$, a $k$-strategy from $X$ to $A$ is a nonempty family of partial homomorphisms on at most
$k$ elements of $X$, closed under restriction. Every member with fewer than $k$ elements in its
domain must extend within the family to any one further element. Width $k(n)$ suffices if every
$n$-element instance $X$ with a $k(n)$-strategy to $A$ maps to $B$.

If a Datalog refutation program uses at most $k$ variables per rule, width $k$ suffices. Indeed,
suppose $X$ has a $k$-strategy to $A$. By induction on derivations, each derived fact on $X$ maps
to a derived fact on $A$ under every member of the strategy defined on its arguments. Restrict the
map to the head tuple of the last rule and extend it to all elements in this rule instance. The
resulting map preserves the input facts, and the induction hypothesis applies to the derived
premises. A derivation of $\bot$ on $X$ would therefore refute $A$ itself, a YES instance. Hence
$X$ maps to $B$.

\paragraph{The obstruction at arity three.}
For $m\ge3$, an $m$-ary polymorphism $g$ is a \emph{weak near-unanimity} (WNU) operation if, for
all $x,y\in D$,
\[
 g(y,x,\ldots,x)=g(x,y,\ldots,x)=\cdots=g(x,\ldots,x,y).
\]
These identities require no idempotence and survive output relabeling. By Atserias and
Dalmau~\cite[Corollary~2 in the full version]{ad}, sublinear consistency width implies a WNU
polymorphism of every arity $m\ge3$.

On the Boolean domain a ternary WNU is symmetric on inputs of weight one and on inputs of weight
two. Without a constant homomorphism, normalizing its diagonal gives one of $A_3,O_3,M_3,P_3$. The
first three yield Datalog programs. To rule out sublinear width in the second row of
Theorem~\ref{thm:logic}, we must exclude parity in every admissible orientation.

\paragraph{Isolation of parity.}
Suppose the first row fails and parity survives in some orientation. Then $T_5$ fails there. Of
the five masks, only 134 is compatible with $P_3$. In each other mask three distinct rows sum to
$000$ over $\F$. Parity is folded, so the XOR normalization of the clause is exact. Mask 134
contains $111$, giving a projected strong row complementary to the forbidden pattern. This rules
out the opposite diagonal, since an original strong extension maps under that opposite diagonal to
a weak clause violation.

We claim that every normalized polymorphism in this orientation is folded. Suppose binary meet
survives. Since $A_3$ fails, three strong rows of some projected clause have meet $b$, the
forbidden tuple, but no two have meet $b$. Each row must therefore have a position where it alone
is zero. These three positions are distinct and exhaust the clause. The rows are $011,101,110$ up
to order, and their parity is $000=b$, a contradiction. Dually, binary join would force the three
unit rows against $111$, again contradicting parity. Now if $f(X)=f(X^c)$ for some support $X$,
identifying inputs within $X$ and within $X^c$ gives binary meet or join by idempotence. This
proves the claim.

In particular $L$ and $H$ are excluded, since identifying their last two inputs gives join and
meet, respectively. With $T_5$ absent and the opposite diagonal impossible, parity therefore puts
the template in the third row whenever the first row fails. The second row has no ternary WNU and
hence cannot have sublinear consistency width.

Return to the third row of Theorem~\ref{thm:logic}. A folded idempotent ternary operation is
determined by its values on the three unit vectors. The possibilities are the projections, $M_3$,
$P_3$ and the three permutations of $T_3$. Majority fails by assumption, and mask 134 excludes
$T_3$ since $001+010-111$ is coordinatewise nonpositive. Folding makes this witness valid for
every sign of the clause. Thus only projections and parity remain.

Let $f$ be any normalized polymorphism. For disjoint $X,Y$, its ternary minor on the three parts
$X,Y,(X\cup Y)^c$ is linear over $\F$. Evaluating at $110,100,010$ gives
$f(X\cup Y)=f(X)\xor f(Y)$. Singleton induction expresses $f$ as an odd linear form, oddness
following from idempotence. Conversely all odd sums preserve the template by the affine-hull
sandwich of Section~\ref{sec:positive}. We have identified the entire oriented minion.

\paragraph{The parity case lies in binary rank logic and outside FPC.}
The affine sandwich yields the upper bound by comparing the ranks of the coefficient and augmented
matrices over $\F$. Fixed local equations define these matrices, using multiplicities modulo two
at repeated variables. For the lower bound use the two ternary equations with right-hand sides
zero and one. In the ICALP version, Atserias--Bulatov--Dawar~\cite[Definition 1 and Theorem
4]{abd} include equations of arities one through three (see also the journal version~\cite{abdj}).
The following gadgets over $\F$ use only the two ternary relations.
\begin{align*}
 x=b &\quad\Longleftrightarrow\quad x+x+x=b,\\
 x+y=b &\quad\Longleftrightarrow\quad
        \exists o\,(x+y+o=b\ \land\ o+o+o=0).
\end{align*}
Use a fresh $o$ per occurrence, even when the terminals coincide. This transfers their
counting-infinitary-logic lower bound to the ternary vocabulary.

We use the fixed-power indicator construction~\cite{bbko}. For each right-hand side let $E$ be its
four satisfying triples. Make a gadget on the 16 elements of $D^E$ with all the relation facts of
$A^E$, and designate the three column vectors of the rows of $E$ as terminals. For a satisfying
row, evaluation at that row extends its terminal assignment to a strong solution. A weak solution
of the diagram is a polymorphism $A^E\to B$. After the one fixed output normalization it is an odd
sum of input coordinates, hence the terminal triple is an odd sum of rows of $E$ and satisfies the
original equation. This is the same normalization at every gadget. Share terminals at common or
repeated variables and give each occurrence its own interiors. The three column vectors are
distinct within each gadget. Fixed tags for vertices and copies indexed by the relation symbol and
occurrence tuple define this replacement by a finite-copy first-order interpretation on unordered
structures. It carries satisfiable systems to strong YES instances, and any weak solution decodes
to a satisfying assignment. An FPC separator would therefore decide ternary XOR in FPC, contrary
to~\cite{abd}. This proves Theorem~\ref{thm:logic}.

For a strict promise example let $O=\{001,010,100,111\}$ be odd parity, impose $O\to\OR_3$ and
retain crisp disequality. Disequality rules out constants and enforces folding. The row $111$
rules out negation. The singleton rows defeat majority, and $001+010-111$ with a cancelling pair
defeats $T_5$. Ternary parity survives, so the least level here is binary rank logic. With the
pair $O\to\OR_3$ alone the constant-one homomorphism would already decide the promise.

\Needspace{12\baselineskip}
\begin{corollary}[A finite test for Datalog]\label{cor:wnu}
For every finite Boolean promise template $(A,B)$ of weak width three, the following conditions
are equivalent.
\begin{enumerate}
\setlength{\itemsep}{0pt}
\item[(i)] $\PCSP(A,B)$ admits a Datalog refutation program.
\item[(ii)] Consistency of width $k(n)=o(n)$ suffices for $\PCSP(A,B)$.
\item[(iii)] $\Pol(A,B)$ contains a ternary WNU and a quaternary WNU.
\end{enumerate}
\end{corollary}
\begin{proof}
A fixed program has a uniform bound on the number of variables per rule, so (i) gives constant
width and hence~(ii). By Atserias and Dalmau~\cite[Corollary~2 in the full version]{ad}, (ii)
gives a WNU of every arity $m\ge3$. Taking $m=3,4$ yields~(iii).

Assume~(iii). The two operations need not be given with the same diagonal. A constant homomorphism
gives~(i) immediately. Otherwise normalize the ternary WNU by its diagonal. The resulting
operation is one of $A_3,O_3,M_3,P_3$, so the template lies in the positive branch. If the first
row of Theorem~\ref{thm:logic} fails, the only possibility is $P_3$. The isolation argument above
then places the template in the third row and leaves just one admissible diagonal.

The quaternary WNU must have this same diagonal. After output normalization it is still a WNU and,
by the description of the third row, has the form
\[
 g(x_1,x_2,x_3,x_4)=\sum_{i=1}^4 a_i x_i,
 \qquad a_i\in\F,\qquad \sum_{i=1}^4 a_i=1.
\]
The WNU identities give the same value on all four unit vectors, so $a_1=a_2=a_3=a_4$. Their sum
is then zero in $\F$, a contradiction. Thus the first row applies and gives~(i).
\end{proof}

Neither arity alone suffices. The strict promise example above has ternary parity but no
quaternary WNU. Conversely, the pinned templates in class~2 of Table~\ref{tab:classes} admit $L$
and hence the symmetric four-input $1/3$ threshold by Lemma~\ref{lem:thirds}. The pins force
idempotence, and the four defining witnesses exclude all four idempotent ternary WNUs.

\Needspace{13\baselineskip}
\section{Formal verification and finite calculations}\label{sec:verify}

The supplement's \name{weak3cnf_combinatorial_dichotomy} quantifies over every positive arity and
every matrix-preserving operation of the original template. It gives the constant,
common-test/block-symmetry and two-certificate branches of Theorem~\ref{thm:main}, including the
five-mark injective choice. The certificate predicates quantify over every completion of a partial
assignment. The folded theorem gives two marks. The public specification checks
\name{SharedCerts f 5} in the negative branch. The large-NAND theorem exhibits two distinct
coordinates whose singletons win, proves uniqueness of their controlling coordinate, and places
both certificates on a common support of size four. The eight-input and folded examples prove the
two lower bounds against these same semantic definitions.

The two census theorems evaluate packed tables of attainable outputs. Lean proves the equalities
used in the census arithmetic. Python compares all $7\cdot256$ packed image bytes with direct
matrix evaluation, providing the link to semantic preservation for these tables. The scripts also
enumerate the two-block tables of Corollary~\ref{cor:block} and check the exact certificate minima
of the eight-input operation.

Run \name{python3 -B verify_all.py --mode full} to reproduce the finite calculations, the
independent C++ enumeration, and the standalone Lean 4.35.0 build. The axiom audit covers every
public theorem and \name{leanchecker -v} replays each project module. The kernel results concern
polymorphisms, certificates and finite arithmetic. Polynomial-time solvability and hardness use
the published BLP+AIP and injective layered theorems. The logical classification and the WNU
criterion (Corollary~\ref{cor:wnu}) are proved in Section~\ref{sec:logic} using published results
on consistency width, rational linear programming and counting logic.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, posed the classification problem for
Boolean promise constraints with weak 3-CNF relations, directed the proof strategy, and take
responsibility for the content of the paper. AI assistants (Codex and Antigravity) contributed to
proof exploration, verification scripting, Lean 4 formalization, and manuscript drafting.

\end{document}